\documentclass[11pt]{article}
\usepackage[margin=25mm,a4paper]{geometry}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\HH}{\mathbb H^2}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\draftnotes}{\paragraph{Generative AI disclosure.} The human investigator initiated and directed the research. OpenAI ChatGPT assisted with exploratory computation, mathematical derivation, code generation, literature searching, editing and manuscript preparation. Generative AI is not listed as an author.}
\author{T. daesaka}
\date{}

\title{An Exact Motion-Word Calculus for Langton's Ant: Continuation, Minimal Seeds and Parametric Decidability}
\hypersetup{pdftitle={An Exact Motion-Word Calculus for Langton's Ant: Continuation, Minimal Seeds and Parametric Decidability},pdfauthor={T. daesaka}}
\begin{document}
\maketitle
\begin{abstract}
We formulate finite motion words of the two-colour Langton ant as partial state transformations described by a terminal isometry, visited cells, first-read constraints and flip parity. The calculus gives a necessary and sufficient condition for concatenation. For a legal first block, a finite defect set determines whether the same word can repeat forever and locates the first failed repetition exactly. For translating words we characterize finite initial colourings that realize the word indefinitely, construct a unique smallest seed for a fixed phase, and express net black-cell production as the number of odd-parity translation orbits. We also prove a parametric result for fixed-depth rotation-word grammars on regular hyperbolic square tilings: under effective rational-function conjugacy hypotheses, the set of integer valences for which a candidate word is legal from an all-white state is Presburger-definable, hence effectively ultimately periodic. These results decide specific word-realization questions, not whether an arbitrary trajectory eventually forms a highway.
\end{abstract}
\noindent\textbf{Keywords:} Langton ant; motion-word calculus; finite seed; Presburger arithmetic; roots of unity\par\medskip
\section{Introduction and scope}
Langton's ant admits a group-action description and its colour sequences can be studied as a symbolic dynamical system \cite{gajardo,general}. Recently many distinct highways have been found for generalized rules \cite{highway}. We address a complementary issue: given a long candidate motion word, what information suffices to certify its composition, repetition or failure? A further issue is whether validity across an infinite family of tilings can be reduced to finitely described arithmetic. Our results are for two colours and a fixed turn-and-flip rule. In particular, Gajardo's forbidden-word criterion \cite[Section~3.1]{gajardo} already assigns the initial colour by the first occurrence of a cell and excludes consecutive same-colour reads of that cell. Our first block-semantics theorem is a reformulation of that observation, with the terminal parity and group action retained to support explicit compositions. The highway condition of \cite[Definition~2]{highway} uses a translated repeating pattern with an unmarked forward background. The results here give complementary tests parameterized by a prescribed word, including a first mismatch, a unique smallest finite seed at a specified phase, and a count of net pigment deposited. We do not claim priority for symbolic coding, initial-colour constraints, or the shifted-pattern definition of a highway. The proposed contributions are its continuation and seed criteria for the group-action setting, and a parametric decidability theorem for a restricted grammar class.

\section{A partial-transformation algebra}
Let $\mathcal C$ be the set of cells and let a frame $g$ in a group act on cells. The reference cell is $o$. The read bit $b\in\{0,1\}$ determines a fixed frame update $a_b$; a step reads and flips $go$, then replaces $g$ by $ga_b$. On a regular tiling, $g$ is a geometric pose. We use $B\subseteq\mathcal C$ for the black set; $\sd$ is symmetric difference.

A formal word $U=u_0\cdots u_{m-1}$ determines $g_0=1$, $g_{i+1}=g_i a_{u_i}$, positions $x_i=g_io$, and terminal frame $F_U=g_m$. Define
\[
E_U=\{x_i:0\le i<m\},\quad
X_U=\{x:\#\{i:x_i=x\}\ \text{is odd}\}.
\]
Call $U$ internally consistent if its letters at successive occurrences of each $x$ alternate. For a consistent word define $R_U$ as the subset of $E_U$ whose first read is $1$.

\begin{theorem}[Exact block semantics; cf. \cite{gajardo}]
A word is executable from $(1,B)$ if and only if it is internally consistent and $B\cap E_U=R_U$. In that case the final state is $(F_U,B\sd X_U)$.
\end{theorem}
\begin{proof}
A cell is flipped once at each visit, so consecutive reads alternate. Its first read equals the initial colour. Conversely those two conditions give the actual colour at every prescribed step, inductively; the final colour is determined by visit parity.
\end{proof}

\begin{theorem}[Composition]
Let $U,V$ be internally consistent. Denote the transported sets by $(E',R',X')=F_U(E_V,R_V,X_V)$ and put $O=E_U\cap E'$. Their concatenation is internally consistent precisely when
\[
(R_U\sd X_U)\cap O=R'\cap O.
\]
If it is consistent, its signature is
\begin{align*}
F_{UV}&=F_UF_V,&E_{UV}&=E_U\cup E',\\
R_{UV}&=R_U\cup(R'\setminus E_U),&X_{UV}&=X_U\sd X'.
\end{align*}
\end{theorem}
\begin{proof}
On a cell visited by both words, the colour after $U$ is its first required colour changed by parity. It must equal the first required colour in $V$. Other cells impose independent initial conditions. All terminal formulas follow from this observation.
\end{proof}
The empty word gives the identity signature. These formulas are associative where compositions are defined, because they are the exact semantics of concatenation. Binary powering can check long repeated blocks without constructing their strings; it need not give polynomial complexity in the word length, since sets themselves can grow.

\section{Exact continuation and the first failure}
Let $W$ have length $P>0$ and consistent signature $(F,E,R,X)$. Suppose its first execution from normalised black set $B_0$ is legal.
\begin{theorem}[Defect criterion]\label{thm:defect}
Define $D=B_0\sd FB_0\sd X$. Then $W$ repeats indefinitely if and only if
\[
D\cap F^j E=\varnothing\qquad (j=1,2,\ldots).
\]
If $r$ is the first positive integer for which the intersection is nonempty, exactly $r$ complete copies execute, and the first mismatch in the next copy is at phase
\[
i_* = \min\{0\le i<P:F^r x_i\in D\}.
\]
Its absolute time, when the first block starts at $T$, is $T+rP+i_*$.
\end{theorem}
\begin{proof}
Under formal repetition, local black sets evolve by $B_{k+1}=F^{-1}(B_k\sd X)$. Thus
\[
B_{k+1}\sd B_k=F^{-(k+1)}D
\]
by induction (the case $k=0$ follows directly). The first block was legal, and the next block has the same initial constraints on $E$ iff this difference is empty there. When all successive differences on $E$ vanish, the first signature theorem gives legal execution inductively. At the first nonzero difference the first visit to a discrepant cell has the wrong colour, since all preceding updates have matched. This proves the phase formula; no real trajectory is asserted after a mismatch.
\end{proof}

For finite sets $D,E$, the criterion becomes a finite orbit calculation if $F$ is a translation of the Euclidean plane or a hyperbolic isometry of $\HH$. Indeed, choose the signed coordinate of the orthogonal projection onto its axis, with $s(Fx)=s(x)+\ell$ and $\ell>0$. The equality $d=F^j e$ implies $j\ell=s(d)-s(e)$ and bounds positive $j$ by the extrema of the finite sets. When the geometry has an effective exact equality test, certified enclosures of $s$ and a positive lower bound on $\ell$ give a finite integer upper bound on $j$, so all candidate equalities can be checked exactly. Alternatively, use an effective orbit-index calculation. For a finite-order $F$ it suffices to examine one order of $F$.
\begin{corollary}
If $F$ has finite order and a word repeats indefinitely, its path is bounded and the complete state returns after at most $\operatorname{ord}(F)$ blocks.
\end{corollary}
\begin{proof}
Let $r=\operatorname{ord}(F)$. The word $W^r$ has identity transform. Repeating it twice requires its flip set to be disjoint from its visited set, hence empty. The full configuration and frame therefore return.
\end{proof}
For an orientation-preserving symmetry of a regular hyperbolic tessellation, a parabolic element cannot occur: its displacement tends to zero along a ray to its unique fixed endpoint, contrary to uniform separation of tile centres and relative denseness of centres. An elliptic element has finite order by local finiteness: the orbit of any centre lies on a compact circle, and an infinite-order rotation would have infinitely many distinct orbit points unless the centre were its fixed point; choose a different centre. Consequently drifting indefinitely periodic words correspond to hyperbolic elements, with speed $\ell/P$ in curvature-$-1$ distance units; a bounded rotation block is not a highway.

\section{Intrinsic finite seeds}
Assume $F$ has free, proper translation orbits (Euclidean translation or hyperbolic axial translation). On each orbit meeting $E$, fix a reference cell $z$ and index it by $F^jz$, $j\in\ZZ$. Define $x_j=1_{F^jz\in X}$ and let $m$ be the smallest index visited in $E$. The future-visited region on this orbit is all indices $j\ge m$. Put
\[
C^*(j)=\left(\sum_{k>j}x_k\right)\bmod 2.
\]
\begin{theorem}[Seed criterion]\label{thm:seed}
A candidate word $W$ can repeat indefinitely from some finite black set if and only if it is internally consistent and, at each visited index $j$, the first required bit equals $C^*(j)$. When this condition holds the complete set of admissible finite black sets is given by $B\cap\bigcup_{n\ge0}F^nE=B^*$, where
\[
B^*=\bigcup_{\text{orbits meeting }E}\{F^jz:j\ge m,\ C^*(j)=1\}.
\]
In particular $B^*$ is finite and is the unique inclusion-minimal and minimum-cardinality seed for this word and phase.
\end{theorem}
\begin{proof}
In block $n$, the physical index read at relative index $j$ is $n+j$. Its pre-block colour equals its initial colour plus $\sum_{k=j+1}^{j+n}x_k$ modulo two. For sufficiently large $n$ the initial colour is zero and the sum stabilises to $C^*(j)$. This proves necessity of the first-read test.

If the initial colour on the future visited region is $C^*$, the same expression equals $C^*(j)$ identically by cancellation of tails. Internal consistency then makes every block legal by induction. Finiteness follows because $C^*(j)=0$ above the largest visited index. Finally, for any future-visited index $l\ge m$, let $j$ be the largest visited index not exceeding $l$. The first physical visit to $l$ occurs in block $l-j$, so its original colour must be $C^*(j)=C^*(l)$. This proves the uniqueness on the future region. Cells elsewhere are irrelevant.
\end{proof}

\begin{corollary}[Net deposition]
For a translation word satisfying Theorem~\ref{thm:seed},
\[
P-2\#\{i:w_i=1\}=
\#\{\text{translation orbits }O:|X\cap O|\text{ is odd}\}.
\]
In particular the net number of black cells added per period is nonnegative.
\end{corollary}
\begin{proof}
Only cells with odd visit parity change the black count. Order such cells in each orbit by decreasing index. Their initial colours alternate $0,1,0,1,\ldots$ by the tail-parity formula. Their contributions are $+1,-1,+1,\ldots$, summing to zero or one. Sum over the orbits.
\end{proof}
Enumeration of the finitely many words of lengths up to a prescribed bound, followed by the intrinsic test, gives a decision procedure for finite-seed highways in that bounded range when orbit equivalence is exact. It does not decide the accessibility of any such word from a particular all-white initial condition.

\section{Parametric rotation grammars}
We now restrict to $\{4,q\}$ and integers $q\ge q_0\ge5$. In a Coxeter matrix representation of this tiling, entries of $a,b$ and the reference centre are fixed rational functions of $\zeta_q=e^{2\pi i/q}$. The matrices $a,b$ are rotations of order $q$ with eigenvalues $1,\zeta_q,\zeta_q^{-1}$ over the complex field. The following definition explicitly excludes arbitrary input-dependent grammar depth.
\begin{definition}
An admissible rotation grammar is a fixed finite tree of concatenations and repetitions with binary leaves. Every repetition count is a nonnegative integer-affine function of $q$ (including constant counts). For every repeated subword, an effective certificate is supplied that its endpoint is the identity or conjugate to $a^r$ or $b^r$ for a fixed integer $r$, with conjugating matrix entries rational functions of $\zeta_q$ whose denominators do not vanish on the domain. Endpoint certificates must be established separately from colour legality.
\end{definition}

\begin{lemma}[Sparse cyclotomic equalities]\label{lem:mann}
For a fixed number $M$ of rational coefficients $c_i$, let $e_i(q,\mathbf x)$ be integer-affine functions with $|\mathbf x|_\infty=O(q)$ on a Presburger-definable domain. The relation
\[
\sum_{i=1}^M c_i\zeta_q^{e_i(q,\mathbf x)}=0
\]
is effectively Presburger-definable.
\end{lemma}
\begin{proof}
Discard zero coefficients. Partition a vanishing sum into minimal nonempty vanishing subsums. By Mann's theorem \cite{mann}, for any such subsum the ratio of any two roots has order dividing $D=\prod_{p\le M,\ p\text{ prime}}p$. Thus one may enumerate all partitions of the $M$ terms and, for each part with representative $j$, the finite choices $d_i\in\{0,\ldots,D-1\}$ such that $d_j=0$ and $\sum c_i\zeta_D^{d_i}=0$ in that part. These are exact constant computations in a number field. The corresponding ratio constraints are equivalent to
\[
D(e_i-e_j)=(d_i+Dk)q
\]
for integer $k$. Since $e_i-e_j=O(q)$, the possible $k$ belong to an explicitly bounded finite interval. Enumerate those values instead of introducing an integer-product term. The resulting finite Boolean combination is linear integer arithmetic. Conversely any enumerated part has zero sum after multiplying the constant vanishing sum by the representative root. The equivalence follows.
\end{proof}

\begin{theorem}[Ultimate periodicity of legal parameters]\label{thm:presburger}
For a fixed admissible rotation grammar producing $S(q)$, the set
\[
\mathcal A_S=\{q\ge q_0:S(q)\text{ is an all-white legal prefix}\}
\]
is effectively definable in Presburger arithmetic. It is therefore ultimately periodic; equivalently, it is a finite set together with finitely many infinite arithmetic progressions. Validity for all $q$ in the domain is decidable.
\end{theorem}
\begin{proof}
A leaf occurrence is described by its finite leaf type and one loop index for each ancestor repetition. Every index has a linear bound $O(q)$, and chronology is lexicographic in these indices and constant branch labels.

For a rotation generator $A$ with eigenvalues $1,\zeta_q,\zeta_q^{-1}$, its $j$-th power can be expressed by spectral projectors,
\[
A^j=\Pi_1+\zeta_q^j\Pi_++\zeta_q^{-j}\Pi_- .
\]
Projector entries are fixed rational functions of $\zeta_q$. The same applies to a certified conjugate of a fixed power, with exponents $rj$. A prefix frame at a given leaf is a finite product of these powers and endpoints of fixed grammar nodes; the fixed tree bounds the number of factors, independently of $q$. The endpoint factors themselves have such representations by recursive expansion. Clearing common nonzero denominators, the equality of two leaf positions is a finite list of sparse Laurent sums with fixed rational coefficients and affine exponents in $q$ and the leaf indices. Lemma~\ref{lem:mann} gives a Presburger formula for position equality. Order and bit labels are also Presburger-definable.

Write $P(u,v)$ for the Presburger relation that leaf occurrences $u,v$ have equal cell centres, and $u\prec v$ for chronology. With quantifiers restricted to the valid leaf occurrences, all-white legality is the explicit formula
\begin{align*}
&\forall u\ (b(u)=1\Rightarrow
      \exists v\,(v\prec u\land P(v,u))),\\[-1mm]
&\forall u,v\ ((u\prec v\land P(u,v)\land b(u)=b(v))\Rightarrow\\
&\hspace{38mm}\exists w\,(u\prec w\prec v\land P(u,w))).
\end{align*} These conditions are equivalent to first-read white and alternating consecutive reads. They use only finite leaf types and first-order quantification over loop indices. Hence $\mathcal A_S$ is definable. The standard effective semilinear-set characterisation of Presburger arithmetic \cite{chistikov} gives ultimate periodicity in one dimension and decidability of the universal claim.
\end{proof}

The result does not yield an efficient numerical bound on the threshold or modulus, since elimination of the quantified constraints and the constant partition enumerations may be extremely expensive. It also does not apply automatically to grammars whose depth grows with $q$, words with unknown endpoint certificates, or infinite highway existence. The concrete $W_3$--$W_{10}$ rotation grammar from our associated computational study meets the finite-grammar hypothesis when all modifications are written at fixed syntactic positions. This gives an in-principle decision procedure, not an evaluation of the resulting semilinear sets.

\begin{corollary}[Prescribed return occurrences]\label{cor:returns}
Suppose the grammar includes a Presburger-definable designation $J(q)$ of leaf occurrences at which a return to the initial cell is claimed. Whether the word is legal and the designated leaves are exactly all its returns before its last update is Presburger-definable in $q$. The same assertion holds if an additional terminal-position check is imposed.
\end{corollary}
\begin{proof}
Let $u_0$ be the first leaf of a nonempty word. Position equality is the relation $P$ constructed in Theorem~\ref{thm:presburger}. Add the formula
$\forall u\ne u_0\ (P(u,u_0)\Leftrightarrow J(u))$ to the legality formula. For the terminal position, multiply the finitely many certified endpoint factors as in the proof of that theorem and apply Lemma~\ref{lem:mann} to compare with the initial centre. The empty-word case is immediate. A designation by leaf types and affine loop-index conditions, rather than an arbitrary polynomial expression in absolute read time, is essential.
\end{proof}

\subsection{An explicitly solved parametric family}
The following specialization illustrates how the equality constraints can be evaluated directly, without enumerating cyclotomic partitions. On a regular square tiling $\{4,q\}$ with $q\ge5$, consider
\[
S_{m,n}(q)=0^{m(q)}1\,0^{n(q)},
\]
where $m,n$ are nonnegative integer-affine functions of $q$. This grammar is admissible, with the repeated generator $a$. The all-white legal parameter set is precisely
\[
\boxed{\{q\ge5:m(q)=q,\ 0\le n(q)\le q\}.}
\]
To see this, the first zero block visits the $q$ different squares incident to the white-turn vertex in cyclic order, returning to the root after $q$ updates. The prescribed black read can occur only when $m=q$: for smaller $m$ the cell is new, and for larger $m$ the preceding zeros already fail. The black move clears the root and sends the next white traversal around the opposite vertex. The two vertex stars share only the root square, since different faces in a face-to-face square tessellation cannot share two nonadjacent vertices. Thus the next $q-1$ new squares and the cleared root are all white; the following square is black because it is the first square just visited in the second star. The second zero block is legal if and only if $n\le q$. Appending a further black read instead imposes $n=q$. These are the eliminated linear constraints of the two-star occurrence-equality calculation. For example, $m(q)=q$ and $n(q)=2q-7$ give the exact nonempty finite parameter set $\{5,6,7\}$; taking $n(q)=q-1$ gives all $q\ge5$. A direct finite check of the example is provided in the supplement, but its all-$q$ conclusion follows from the argument. This elementary example is a specialization of the arithmetic approach, not a general quantifier-elimination implementation for the higher hierarchy.

\section{Computational examples}
Exact coordinates for $\{4,q\}$ are obtained in $\ZZ[2+2\cos(2\pi/q)]$. The attached code checks the composition formula against direct replay, normalises translation orbits by integer exponents and verifies sparse vanishing sums against ordinary polynomial reduction. The prior sparse benchmark compared 2,070 cases (172 vanishing sums), with no disagreements. The comparison is a finite implementation test, not a proof of Mann's theorem.

The companion exact profile and defect-set tests certified the following two all-white highways. The minimum seed over phases means the minimum for cyclic shifts of this particular word, not the smallest seed among all possible highways.
\begin{table}[!htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$q$&$T$&$P$&Net black&Seed at $T$&Min. over phases\\\midrule
5&336525&19345&5947&442&332\\
6&477334&2472155&1063901&8783&2494\\\bottomrule
\end{tabular}
\caption{Archived exact profile certificates. Both primitive periods and the immediately preceding failure of periodicity were checked.}
\end{table}
These calculations keep the initial all-white replay and the altered minimum-seed initial states distinct. A separate finite benchmark $q=5,\ldots,20$ of the early rotation block of length $q^3-5q+1$ uses Theorem~\ref{thm:defect} to locate the first mismatch after $q-2$ complete copies, at phase two of the next copy. The all-$q$ proof of this specific failure formula is not claimed.

\section{Discussion}
The defect and tail-parity criteria exploit both displacement geometry and exact chronological parity. They can be used with a given candidate even when the full ant trajectory is too long to simulate. General ant symbolic dynamics and highway constructions predate this work; the first-read and forbidden-word criteria are explicitly credited above; the relation of the minimum-seed and deposition formulas to other prior formulations remains to be investigated. The parametric theorem joins finite-depth rotation certificates, sparse cyclotomic equalities and first-order arithmetic; the actual threshold for the higher flower hierarchy is an open computational target.

\paragraph{Reproducibility.} The supplementary files accepted by Hexagon are included in the ancillary directory; the complete working archive also includes source and data formats not supported by Hexagon.  The archive supplies the signature and defect implementations, the profile C++ verifier and data, and the sparse-root-sum benchmark, and the finite regression script \texttt{parametric\_two\_star.js} (7,408 candidate words on $q=5,\ldots,20$, checking the two-star example with and without a final black read). File and run instructions are in its README. No general quantifier-elimination implementation has been delivered; Theorem~\ref{thm:presburger} is a mathematical effective reduction.\draftnotes

\end{document}